\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.8in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\allowdisplaybreaks[1]
\newtheorem*{mainanswer}{Main theorem}
\newtheorem{extension}{Theorem}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\Ex}{\mathbb{E}}
\newcommand{\inner}[2]{\langle #1,#2\rangle_\pi}
\newcommand{\norm}[1]{\lVert #1\rVert_\pi}
\newcommand{\GTR}{\ensuremath{\mathrm{GTR}+\Gamma+\mathrm{I}}}
\hypersetup{
  pdftitle={Four taxa identify the GTR model with gamma rates and invariant sites},
  pdfauthor={Formal Phylogenetics},
  pdfsubject={Global identifiability of a phylogenetic model with a shared rate across branches},
  pdfkeywords={phylogenetics, reversible Markov chains, quartet, invariant sites, gamma rates}
}

\title[Quartet identification with invariant sites]{Four taxa identify the GTR model
with gamma rates and invariant sites}
\author{Formal Phylogenetics}
\date{}

\begin{document}
\begin{abstract}
Allman, An\'e and Rhodes asked whether site patterns determine both
the tree and the parameters of a reversible DNA model with continuous
gamma rates and invariant sites. Chai and Housworth proved generic
identifiability. We show that four taxa at positive mutual distances
suffice for every normalized irreducible generator, every positive
gamma shape and every invariant fraction below one. This includes
equidistant trees and repeated eigenvalues.

The difficulty is to distinguish sites that cannot change from sites
that change very slowly. Products of functions of the observed states
measure the rate distribution at sums of branch lengths. A different
rate distribution would have to preserve incompatible addition rules
among these measurements.

We extend the result to every finite alphabet with at least three
states. Both thresholds are sharp. Distinct parameters can give the
same distribution on three taxa, or on four taxa with two states.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{The question}
A column of a DNA alignment might consist entirely of the same
nucleotide because the site cannot change. It might also come from
a variable site that happened to evolve slowly. Can the distribution
of columns distinguish the two explanations when even the tree and
the substitution rates are unknown?

Allman, An\'e and Rhodes \cite[\S7, p.~244]{aar} posed this question
in 2008 for the general time-reversible model with continuous gamma
rates and invariant sites, abbreviated \GTR. They asked for the tree
topology and all numerical parameters. They conjectured generic
identifiability and left the possibility of exceptional parameters
open. Chai and Housworth \cite[Theorem~1]{CH} proved the generic
result using pairs of taxa. They asked whether joint distributions
on more taxa could settle the exceptional cases. Among these are
the equal-input models, including the Jukes--Cantor model.

We use the following model throughout. The tree is unrooted, with
labeled leaves, no vertices of degree two and positive internal edge
lengths. A pendant length may be zero, provided distinct leaves have
positive distance. We allow multifurcations. On a finite state space
of size $k$, let $Q$ be an irreducible Markov generator reversible
with respect to a positive probability vector $\pi$. We fix the scale by
\[
 -\sum_x \pi_x Q_{xx}=1.
\]
At a site draw a single rate $R$. It is zero with probability
$p\in[0,1)$ and otherwise has a gamma law of shape $\alpha>0$
and mean one. Choose any root with distribution $\pi$ independently
of $R$. Conditional on $R$, evolve down the tree with independent
transitions on descendant branches given their initial states,
using $\exp(R t Q)$ on an edge of length $t$. Reversibility makes
the choice of root immaterial. Both classes have composition $\pi$.

\subsection{The answer}
Four taxa suffice even in the exceptional cases. The object observed
is the probability of every assignment of a state to each labeled
leaf, for one site. Identifiability means that equality of these
probabilities forces equality of the parameters.

\begin{mainanswer}
For DNA $(k=4)$ and at least four taxa, the site-pattern distribution
determines the unrooted tree, every edge length, $\pi$, $Q$, $\alpha$
and $p$ at every parameter point of this model.
\end{mainanswer}

This answers the all-parameter question for DNA. The model includes
the positive off-diagonal generators in \cite[\S2.1]{aar} and allows
some individual transition rates to vanish under irreducibility.
Our edge lengths measure expected substitutions at a variable site.
Multiplying them by $1-p$ gives the lengths in the unconditional
mean-one convention of \cite{aar}. This conversion is unique because
$p<1$. A zero internal edge would only name a resolution of a
multifurcation and is contracted. The separate problem of discretizing
the gamma law is outside the theorem.

\subsection{Extensions}
The equal-input obstruction to the pairwise argument is present
on every alphabet. Other obstructions depend on the dimensions of
the eigenspaces of $Q$. This leads to a sharp question about how
many observable states are needed.

\begin{extension}[Alphabet size]\label{ext:alphabet}
The main theorem holds for every finite $k\ge3$. In fact, the
joint distribution on any one quartet and the probability of
observing a fixed state at both ends of each remaining leaf pair
suffice.
\end{extension}

On a larger alphabet a repeated eigenvalue can hide many independent
directions. On three states the problem is reversed. Each of two
distinct positive decays has only one direction. The argument for DNA
works in every larger dimension, while our treatment of three states makes
a different use of mixed moments.

\begin{extension}[Sharpness]\label{ext:threshold}
For every $k\ge3$ there are distinct parameter choices with identical
full distributions on a three-leaf tree. Indeed, for arbitrarily many
taxa the models can agree on all triple marginals. For $k=2$ a
collision of full laws can occur
even on a resolved quartet. These examples have strictly positive
edge lengths.
\end{extension}

Thus the bounds are uniform thresholds. A particular three-taxon
distribution can carry more information than the examples in
Theorem~\ref{ext:threshold}.

A different assumption concerns the constant patterns. Could
the invariant sites themselves have a different base composition?
For the equal-input model, in which the instantaneous rate of a
change depends only on its destination, this assumption can be removed.

\begin{extension}[Invariant composition]\label{prop:separate}
For equal-input generators on $k\ge3$ states the main conclusion
holds with an arbitrary distribution on the state of an invariant
site. This distribution is identified whenever $p>0$.
\end{extension}

\subsection{Prior work}
Rogers \cite{rogers} proposed a pairwise recovery argument for
\GTR. Allman, An\'e and Rhodes \cite[Appendix~A]{aar} identified
gaps in that argument. Their Theorem~1 establishes identifiability
from triples for the gamma model without an unknown invariant class,
generically for general alphabets and everywhere for DNA.
For the same gamma model Steel \cite[Theorem~3.1]{steel} exhibited
distinct trees with identical pair distributions. Adding an identical
invariant component preserves his equality. Wu and Susko
\cite[Theorem~1]{wu} gave conditions for pairwise recovery with
gamma rates alone.

For \GTR, Chai and Housworth \cite[pp.~713--718]{CH} showed that
two distinct positive eigenvalues of $-Q$ and three distinct distances
suffice, as do three such eigenvalues and two distances. They explained
the dimension obstruction on an equal-input tripod and raised a more
specific question about equations from triple marginals. Our proof
uses four-way information. Allman, Rhodes and Sullivant
\cite[p.~1050]{ars} singled out the open F81 case with both sources
of rate variation. Wu and Peng \cite[Proposition~4.2]{wp} use a
generic three-taxon inversion in a study of mixtures, under spectral
and distance conditions. Here the decays and the distances can have arbitrary multiplicities.

\subsection{Proof strategy}
Consider two candidate rate laws. A pair of taxa gives a value of
the Laplace transform of the rate law at a distance times a decay
rate. The same value under the second law determines a new argument.
This change of scale must work for every pair. When too many pairs
give the same measurement, higher moments supply new arguments, such
as the length of a subtree spanning three leaves.

The key constraint is addition. A subtree can contain paths that are
disjoint or share an edge, and their lengths satisfy different
addition rules. Section~\ref{sec:main} shows that a nonlinear
change of scale cannot preserve the resulting identities. The main
work is to extract the right sums from the observed distribution
when the spectral coefficients of some moments vanish. In the
three-state case, Section~\ref{sec:ternary} replaces one of the
addition rules by a comparison of increments over half a pair distance.
\section{Proof of the main theorem}\label{sec:main}

Our task is to identify the invariant fraction and the gamma shape.
Once these are known, even a single pair determines the normalized
generator. We work with $k\ge3$ until a dimension restriction is
needed.

\subsection{What the data measure}
Divide all edge lengths by $\alpha$, writing $\tau$ for a path distance in
these scaled units. The random variable $Z=\alpha R$ has positive
part of shape $\alpha$ and rate one. Thus
\begin{equation}\label{eq:laplace}
 L(x)=\Ex e^{-xZ}
 =p+\frac{1-p}{\Gamma(\alpha)}
      \int_0^\infty z^{\alpha-1}e^{-(1+x)z}\,dz
 =p+(1-p)(1+x)^{-\alpha}.
\end{equation}
The function $L$ is strictly decreasing on $[0,\infty)$. Denote the
analogous transform of a competing model by
$M(y)=q+(1-q)(1+y)^{-\beta}$.

Use the inner product $\inner{f}{g}=\sum_x\pi_x f(x)g(x)$.
Detailed balance makes $-Q$ self-adjoint and
\[
 \inner{f}{-Qf}=\tfrac12\sum_{x\ne y}\pi_x Q_{xy}(f(x)-f(y))^2.
\]
Irreducibility makes the kernel precisely the constants. Write $u_i$
for a real orthonormal eigenbasis with $u_0=1$, and $\lambda_i$
for its eigenvalues, called decays. A transition over a scaled edge
of length $a$, conditional on $Z$, acts on $u_i$ by multiplication
by $e^{-Za\lambda_i}$. Consequently the joint table $J$ of a pair
at scaled distance $\tau$ gives the conditional operator
$\operatorname{diag}(\pi)^{-1}J$ with eigenvalues $L(\tau\lambda_i)$.
The pair and triple observations below use the argument of
Allman, An\'e and Rhodes \cite[Proposition~1]{aar}.

\begin{lemma}\label{lem:common}
Two models with the same pair table at positive distances admit the same
ordered orthonormal eigenbasis. This basis diagonalizes every transition
operator of both models.
\end{lemma}
\begin{proof}
The marginal gives $\pi$. In the respective bases $u_i$ and $v_j$ the
pair operators have eigenvalues $L(\tau\lambda_i)$ and $M(\tau'\mu_j)$.
By self-adjointness, a nonzero inner product $\langle u_i,v_j\rangle$
forces these eigenvalues to agree. Each vector overlaps some vector
in the other basis, by completeness. Since $M$ strictly decreases,
all $v_j$ overlapping a given $u_i$ have the same decay $\mu_j$.
Assign this value to $u_i$. Expansion in the other basis shows that
every function of the second generator acts diagonally in the first
basis with the assigned values. Strict decrease of both transforms
preserves the order and ties of the decays.
\end{proof}

In particular the ordering and ties of pair distances are observable.
For any fixed positive decay its pair eigenvalue decreases strictly
with distance.

\begin{lemma}\label{lem:invert}
At known $p,\alpha$, a pair table at positive distance determines
the distance and $Q$.
\end{lemma}
\begin{proof}
In the common basis of Lemma~\ref{lem:common}, apply $L^{-1}$
to the eigenvalues of the conditional operator.
This recovers $-\tau Q$, including on repeated eigenspaces. Its diagonal
has $\pi$-weighted mean $\tau$. Divide by $\tau$ and return to physical
length units by multiplying the distance by $\alpha$.
\end{proof}

Write $X_i$ for the state at leaf $i$. Conditional independence at
the median of three leaves with scaled arms $a,b,c$ gives
\begin{equation}\label{eq:triple}
 \Ex[u_i(X_1)u_j(X_2)u_k(X_3)]
 =\inner{u_i u_j}{u_k}\, L(a\lambda_i+b\lambda_j+c\lambda_k).
\end{equation}
Products of functions on states are pointwise. Call the symmetric
form $(f,g,h)\mapsto\inner{fg}{h}$ on an eigenspace its
\emph{cubic}. If this form is nonzero, \eqref{eq:triple} gives the
transform at the total length of any induced tripod times that decay.

For a quartet write $12|34$ for the split separating leaves $1,2$
from $3,4$. We use the same drawing with $e=0$ for a star.
Set $A=a+b$, $C=c+d$ and $S=A+C$.
\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(178,66)
\put(18,57){\line(2,-1){48}}
\put(18,9){\line(2,1){48}}
\put(112,33){\line(2,1){48}}
\put(112,33){\line(2,-1){48}}
\put(66,33){\line(1,0){46}}
\multiput(66,33)(46,0){2}{\circle*{3.5}}
\put(10,57){\makebox(0,0){$1$}}
\put(10,9){\makebox(0,0){$2$}}
\put(168,57){\makebox(0,0){$3$}}
\put(168,9){\makebox(0,0){$4$}}
\put(45,53){\makebox(0,0){$a$}}
\put(45,13){\makebox(0,0){$b$}}
\put(133,53){\makebox(0,0){$c$}}
\put(133,13){\makebox(0,0){$d$}}
\put(89,42){\makebox(0,0){$e$}}
\end{picture}
\end{center}
Let $T(f_1,f_2,f_3,f_4)=\Ex\prod_{i=1}^4 f_i(X_i)$.
Propagate the leaf functions to the two ends of the middle edge.
At each end this produces the product of the two functions times
their pendant exponential factors. Expand the product at the right
end in the basis $u_m$ and propagate it to the left end. Taking the
inner product there and averaging by \eqref{eq:laplace} gives
\begin{equation}\label{eq:four}
\begin{aligned}
 T(u_i,u_j,u_k,u_l)&=\sum_m \inner{u_i u_j}{u_m}
       \inner{u_k u_l}{u_m}\,L(B+e\lambda_m),\\
B&=a\lambda_i+b\lambda_j+c\lambda_k+d\lambda_l .
\end{aligned}
\end{equation}
The same calculation works for arbitrary vectors in the respective
eigenspaces. Within a repeated eigenspace the sum of the coefficients
is the inner product of the two projected products.

\subsection{The change of scale between rate laws}
Order the candidates so that $p\ge q$. Set
\[
 D=\frac{p-q}{1-p},\qquad b_0=1/\beta,\qquad
 \Phi(x)=\bigl(D+(1+x)^{-\alpha}\bigr)^{-b_0}.
\]

Every observation $L(x)=M(y)$ implies
\begin{equation}\label{eq:change}
 \Phi(x)-\Phi(0)=K y,\qquad K=\left(\frac{1-q}{1-p}\right)^{-b_0}>0.
\end{equation}
In particular, any linear identity among the arguments in the
second model must hold for $f(x)=\Phi(0)-\Phi(x)$ in the first.

Write $D_h f(t)=f(t+h)-f(t)$. We say a function $g$ has
property $(V)$ if for $0\le x<y<z$,
\[
 g(x)\le g(y)\quad\Longrightarrow\quad g(y)<g(z).
\]
This permits a decrease followed by an increase.

\begin{lemma}\label{lem:secant}
If $(p,\alpha)\ne(q,\beta)$, then $f'$ and every $D_h f$ with
$h>0$ have property $(V)$.
\end{lemma}
\begin{proof}
A differentiable function $G$ has $(V)$ whenever $G'(x)\ge0$
implies $G'(y)>0$ at every later point. Apply the mean value theorem
on the two successive intervals in the definition.
For $u=1+x$ and $W=D+u^{-\alpha}$,
\[
 \Phi'=\alpha b_0 W^{-b_0-1}u^{-\alpha-1},\qquad
 f''=\frac{\Phi'}{u W}\left((\alpha+1)D+
        (1-\alpha b_0)u^{-\alpha}\right).
\]
The bracket is everywhere positive or strictly increasing, except
when $D=0$ and $\alpha b_0=1$. Thus $f'$ has $(V)$.

If $g$ has $(V)$ and $g(x)\le g(y)$ for $x<y$, moving the endpoints
to $x'<y'$ with $x<x'$ and $y\le y'$ gives $g(x')<g(y')$.
For $x'<y$ we have $g(x')<g(y)$, since the reverse inequality would
give a contradiction on $x,x',y$. If $y'>y$ use $(V)$ on $x,y,y'$.
For $x'\ge y$ apply $(V)$ successively, omitting repeated points.
Apply this comparison to $g=f'$ on $[t,t+h]$ and $[t',t'+h]$
for $t'>t$. It gives the required derivative sign condition for $D_h f$.
\end{proof}

\subsection{Two ways to recognize addition}
For a positive pair $x,y$, suppose we can read $L(x),L(y),L(x+y)$,
and that the competing readings have the same addition rule.
Then \eqref{eq:change} gives $f(x+y)=f(x)+f(y)$.
Two occurrences of this rule often identify the rate law.

\begin{lemma}[Expanding rectangles]\label{lem:expand}
Suppose the addition rule is observed at $(x,y)$ and $(X,Y)$,
where $0<x<X$ and $0<y\le Y$ in both models. Then $L=M$.
\end{lemma}
\begin{proof}
If the rate parameters differ, $D_y f(0)=D_y f(x)$ implies
$D_y f(X)>D_y f(0)$ by Lemma~\ref{lem:secant}. Equivalently,
$D_X f(y)>D_X f(0)$. The inequality persists at $Y\ge y$, in
contradiction to the second addition rule.
\end{proof}

A different comparison uses the actual overlap of paths in the
quartet. In the next lemma a common positive decay is absorbed into
the lengths in each model. Its value may differ between models.

\begin{lemma}[Overlapping paths]\label{lem:overlap}
On a known split the values of $L$ at
\begin{equation}\label{eq:seven}
  A,\ C,\ S,\ e+a+c,\ e+A+c,\ e+a+C,\ e+S
\end{equation}
determine $p,\alpha$ and the five lengths, if $b,d>0$ and
$e+a+c>0$.
\end{lemma}
\begin{proof}
Suppose a second such list agrees. If the rate laws differ, the
function $f$ must satisfy
\begin{align*}
 f(S)&=f(A)+f(C),\\
 f(e+S)+f(e+a+c)&=f(e+A+c)+f(e+a+C).
\end{align*}
The first equality gives $D_C f(0)=D_C f(A)$. By $(V)$,
$D_C f(a)\le D_C f(A)$, strictly if $a>0$. Thus
$D_{A-a}f(a)\le D_{A-a}f(a+C)$.
Move the endpoints to $e+a+c,e+a+C$. If $e+c>0$, the comparison
in Lemma~\ref{lem:secant} is strict. If $e+c=0$, the endpoints
stay fixed but $a>0$, so strictness already holds.
This contradicts the second equality.

Finally, invert $L$. Subtract the fourth argument in
\eqref{eq:seven} from the fifth and sixth to obtain $b,d$.
The first two arguments give $a,c$ and the fourth then gives $e$.
\end{proof}

\subsection{When pairs suffice}
We give a proof of the analytic step in the pairwise criterion
that works for every $D\ge0$.
\begin{lemma}[The grid of Chai and Housworth]\label{lem:grid}
Suppose that $x_1<x_2<x_3$ and $y_1<y_2<y_3$ are positive.
For $B,A>1$, assume that $L(x_j)=M(y_j)$ and $L(Bx_j)=M(Ay_j)$ for each $j$.
Then $L=M$.
\end{lemma}
\begin{proof}
Here is a direct proof of the grid criterion in \cite[Appendix, Proposition~1]{CH}.
Order the models by $p\ge q$. The function
$\Phi(Bx)-\Phi(0)-A(\Phi(x)-\Phi(0))$ vanishes at $0,x_1,x_2,x_3$.
By Rolle's theorem $\Phi'(x)/\Phi'(Bx)$ takes the value $B/A$ at three
distinct positive points, so its derivative vanishes at least twice.
Put $u=1+x$, $v=1+Bx$, $a=\alpha b_0-1$, and $c=\alpha+1$.
The logarithmic derivative of the ratio is $H(u)/u-BH(v)/v$, where
\[
 H(u)=\frac{a-cD u^\alpha}{1+D u^\alpha}.
\]
Since $Bu-v=B-1$, its zeros satisfy
\[
 (B-1)(a-cD v^\alpha)
 =v(a+c)D\frac{u^\alpha}{1+D u^\alpha}
 \left( (v/u)^\alpha-1\right).
\]
Indeed, write $v(H(u)-H(v))=(B-1)H(v)$ and clear denominators.
For $D>0$ the left side strictly decreases. The right side increases,
since $a+c=\alpha(b_0+1)>0$ and $v/u$ increases from one.
For $D=0$ a zero requires $a=0$. This gives $p=q$ and $\alpha=\beta$.
\end{proof}

\begin{proposition}\label{prop:pair}
The pair tables alone determine the rate law, the normalized generator and
all distances if there are two distinct positive decays and three distinct
distances, or three distinct positive decays and two distinct distances.
\end{proposition}
\begin{proof}
This is the criterion of Chai and Housworth \cite[Theorem~1]{CH}.
Use Lemma~\ref{lem:common} at any pair. The common eigenbasis works for all
pairs, so the order and ties of all distances agree, by strict decrease at
a positive decay. In the first case of the proposition, multiply the
three increasing distances by the smaller decay and use the ratio of
the larger to the smaller decay as the multiplier in Lemma~\ref{lem:grid},
in each model. In the second case, interchange distances and decays.
Thus $L=M$. Pair inversion as in Lemma~\ref{lem:invert} finishes the proof.
\end{proof}

\subsection{One positive decay}
Suppose the only positive decay is $\lambda$. By
Lemma~\ref{lem:common} this holds in both models.
Then $Q=\lambda(\boldsymbol{1}\pi^{\mathsf T}-I)$, the
\emph{equal-input} generator. For this subsection absorb $\lambda$
into every scaled length. Conditional on $Z$, an edge of length
$x$ copies the initial state with probability $e^{-Zx}$ and
otherwise draws afresh from $\pi$.

Cut the edges that draw afresh. This gives a random partition of
the leaves into connected groups. Each group independently receives
one color drawn from $\pi$. The construction and the triangular
argument for coloring the blocks are due to Casanellas and Steel
\cite[Proposition~2 and Lemma~7(a)]{cs}. Their Theorem~2 treats
independence on a fixed tree. We give the comparison across possible
splits because four singletons cannot all have distinct colors on
three states.

\begin{lemma}\label{lem:color}
For positive fixed frequencies on at least three states, the pattern law of
an equal-input quartet determines the weights of its random partitions,
even when competing models have different splits.
\end{lemma}
\begin{proof}
Let $\delta_\rho$ be the difference in weights at a partition $\rho$,
with $0$ denoting four singletons. Choose a pairing $ij|kl$ incompatible
with both proposed splits. Its weight is zero in both models because
the paths joining the respective pairs would intersect.
Take distinct states $x,y,z$. In the order $i,j,k,l$, equality at
$x,x,y,z$ gives $\delta_{ij}=-\pi_x\delta_0$, after division by
$\pi_x\pi_y\pi_z$, where $ij$ denotes the partition joining this pair alone.
Likewise $x,z,y,y$ gives $\delta_{kl}=-\pi_y\delta_0$.
Evaluating at $x,x,y,y$ and dividing by $\pi_x\pi_y$ gives
\[
 0=\pi_x\pi_y\delta_0+\pi_y\delta_{ij}+\pi_x\delta_{kl}.
\]
Thus $\delta_0=0$. In order of decreasing block count, assign distinct
states to the blocks of every remaining partition. Only refinements
contribute to this pattern. The strict refinements already have zero
difference and the diagonal coefficient is positive.
\end{proof}

\begin{proposition}\label{prop:equal}
The full equal-input quartet law determines the model on any
alphabet with at least three states.
\end{proposition}
\begin{proof}
Let $w_\sigma$ denote the probability of the exact partition
$\sigma$. For a partition $\rho$ let $B_\rho$ be the length of
the union of the paths connecting the members of each block.
No cut may occur in this union if every block is to stay connected.
Thus
\begin{equation}\label{eq:forest}
 \sum_{\sigma\text{ coarser than or equal to }\rho} w_\sigma
     =L(B_\rho).
\end{equation}
As an example, the pairing $12|34$ gives $L(S)$ because the two
paths avoid the internal edge. Either other pairing gives $L(S+e)$.
By Lemma~\ref{lem:color} these sums are known. The pairing with
the largest value identifies the split when $e>0$. A tie for the largest value identifies
a star, for which we may use any pairing.

Pair distances and their order let us put the longer pendant second
on each side, with arbitrary tie breaking. For example, comparing
the distances $13$ and $23$ compares $a$ and $b$. The same choices
work in both models and give $b,d>0$. The pairings just used give
the third and last entries of \eqref{eq:seven}. Single pairs
$12,34,13$ and the triples $123,134$ furnish the rest.
Lemma~\ref{lem:overlap} now applies. Finally,
$\lambda=(1-\sum_x\pi_x^2)^{-1}$ by normalization.
\end{proof}

\subsection{Few distinct distances}
Assume that there are at least two positive decays and that
Proposition~\ref{prop:pair} does not apply. There are at most two
distinct distances. The new distances must be an affine function of the old ones
with positive slope, since their order and ties agree.
The sums for the three pairings therefore have the same order and
ties as well. On $12|34$ these sums are $S,S+2e,S+2e$.
Hence both models have the same split or both are stars.

On a star, for a unit vector $u$ of decay $\lambda$,
\[
 T(u,u,u,u)=\norm{u^2}^2 L(\lambda S).
\]
Together with the two within-pair readings this gives the
addition rule for $(\lambda A,\lambda C)$. Choose two distinct
decays and apply Lemma~\ref{lem:expand}.

Another immediate case is a mode $v$ of positive decay $\mu$ with
$v^2=1$ pointwise. For any unit mode $u$ of positive decay $\lambda$,
\eqref{eq:four} gives $T(u,u,v,v)=L(\lambda A+\mu C)$.
Varying $\lambda$ alone gives the expanding rectangles. In both
arguments the order of the decays is the same in both models by
Lemma~\ref{lem:common}.

The remaining quartet is resolved, with exactly two pair distances
$s<l$ and exactly two positive decays. A single distance would force
a star. Three positive decays would give the transposed grid.

\begin{lemma}\label{lem:tied}
A common relabeling in both models gives
\begin{equation}\label{eq:tied}
 c=d=r=s/2,\qquad a\le b,\qquad r\le b\le l/2,\qquad b+e+r=l.
\end{equation}
\end{lemma}
\begin{proof}
Order the pendants within each cherry. If both inequalities were
strict, $a+c+e<a+d+e<b+d+e$ would give three distances.
The largest crossing distance is $l$ because the crossing sum
strictly exceeds the sum of the within-cherry distances.
If a tied cherry has length sum $l$, every crossing distance must
be $l$, since the crossing sum exceeds $s+l$. The other cherry is
then tied, with sum $s$. Thus we can take $c=d=s/2$.

If $a=b$, the bounds on $b$ follow from $s\le a+b\le l$.
Otherwise the crosses have values $s,l$, so $a+b+s<s+l$ gives
$a+b=s$. Subtracting the crosses gives $b-a=l-s$, hence $b=l/2$.
All ordering and equality tests used here are visible in the pair
tables, including equality of pendants on a given side.
\end{proof}

If both positive eigenspaces have nonzero cubic, there is another
grid. The tripod on leaves $2,3,4$ has total length $l+r>l$.
Equation~\eqref{eq:triple} reads the transform there at either decay.
Together with $s,l$ it supplies the three arguments per decay in
Lemma~\ref{lem:grid}.

\subsection{A vanishing cubic}
It remains to treat a positive eigenspace $F$ with identically zero
cubic. Write $E$ for the other positive eigenspace and $\mu,\lambda$
for their respective decays. These spaces, including their
multiplicities, are common to the two models. For $v,w\in F$ the
product $vw$ is orthogonal to $F$, so its centered part
$vw-\inner{v}{w}$ belongs to $E$. This restricts the possible
terms in \eqref{eq:four}.

\begin{lemma}\label{lem:multiple}
If $\dim F\ge2$ and $F$ has zero cubic, the fourth moments
determine $L(\mu S)$ and $L(\mu A+\lambda C)$.
\end{lemma}
\begin{proof}
Choose orthogonal $v,w\in F$ with $z=vw\ne0$.
If an orthonormal pair has zero product, its sum and difference work,
since their product is the difference of nonzero squares with disjoint supports.
Write $a_0=\langle v,v\rangle$ and $y=v^2-a_0$. Both $y$ and $z$ belong to $E$.
The moment $T(v,w,v,w)$ is $\|z\|^2 L(\mu S+\lambda e)$, so
$T(v,v,v,v)=a_0^2 L(\mu S)+\|y\|^2 L(\mu S+\lambda e)$ supplies the first reading.
For the second, take
\[
 T(v,v,z,z)-T(v,w,z,y)=a_0\|z\|^2L(\mu A+\lambda C).
\]
The terms with an $E$ mode on the middle edge cancel because both have
coefficient $\langle y,z^2\rangle$.
\end{proof}

\begin{lemma}\label{lem:simple}
Suppose $F$ is spanned by a unit zero-cubic $w$ with $w^2\ne1$, and
$\dim E\ge2$. The cubic on $E$ is nonzero, and the fourth moments
determine $L(\lambda S)$ and $L(\lambda(S+e))$.
\end{lemma}
\begin{proof}
Diagonalize $\langle w f,g\rangle$ on $E$ in an orthonormal basis $f_i$.
Write $w^2=1+\sum_i s_i f_i$ and $w f_i=s_i w+b_i f_i$.
Some $s_i$ is nonzero. For $i\ne j$, $f_i f_j$ belongs to $E$.
Some such product is nonzero. Otherwise, at any state with $w\ne0$
each $f_i$ with $s_i\ne0$ would be nonzero, leaving only one such $i$.
Take $j\ne i$ and a state with $f_j\ne0$. There $f_i=0$ and hence $w=0$
by the formula for $wf_i$. But $w^2=1$ there.
A nonzero product gives a nonzero cubic by pairing with itself, and
$T(f_i,f_j,f_i,f_j)=\|f_i f_j\|^2L(\lambda(S+e))$.
In $T(f_i,f_i,f_j,f_j)$, the projection of $f_i^2$ onto $E$ is
$f_i^2-1-b_iw$. Thus the coefficient of the term just recovered is
$\inner{f_i^2-1-b_iw}{f_j^2-1-b_jw}$. Subtract this contribution
for every $i,j$. What remains is
\[
 L(\lambda S)+b_i b_j L(\lambda S+\mu e).
\]
These values give the first term unless all $b_i$ equal the same nonzero $b$.
In that case $(wf_i)f_j=(wf_j)f_i$ gives $b(s_i f_j-s_j f_i)=0$.
Pairing with $f_j$ contradicts $s_i\ne0$ for $j\ne i$.
\end{proof}

\begin{proposition}\label{prop:core}
On a quartet the rate parameters are identifiable for $k\ge4$.
For $k=3$ the only case still to check is a resolved quartet
with two distinct distances, two positive decays, a vanishing
cubic and no positive mode with square one.
\end{proposition}
\begin{proof}
In Lemma~\ref{lem:multiple}, the pure and mixed readings give the
addition rule for $(\mu C,\mu A)$ and $(\lambda C,\mu A)$.
Order the first coordinates and apply Lemma~\ref{lem:expand}.
In Lemma~\ref{lem:simple}, we have $L(\lambda S)$ and
$L(\lambda(S+e))$. The nonzero cubic on $E$ supplies the two
triple readings in \eqref{eq:seven}, and pair readings complete
the list. Put $a\le b$ and $c\le d$ as before and apply
Lemma~\ref{lem:overlap} at decay $\lambda$.

These alternatives exhaust the vanishing-cubic case unless
$\dim F=\dim E=1$. Since the mean-zero space has dimension $k-1$,
this last possibility requires $k=3$.
\end{proof}

\subsection{From the quartet to the full tree}
\begin{lemma}\label{lem:scalar}
Once the rate law and generator are known, a single diagonal entry of a
pair table determines its distance.
\end{lemma}
\begin{proof}
For a state $x$ the entry equals
$\pi_x^2\sum_i u_i(x)^2 L(\lambda_i \tau)$.
Each summand is nonincreasing in $\tau$. At least one positive decay
has $u_i(x)\ne0$, since otherwise the indicator of $x$ would be
constant by the expansion in the basis. Its summand decreases strictly.
\end{proof}

\begin{proof}[Proof of the main theorem]
The marginal on any four leaves follows the same model. Conditional
on the common rate, suppressing a degree-two vertex composes its two
transition matrices and adds their lengths. Averaging over the
rate then gives the quartet law. By Proposition~\ref{prop:core}
and Lemma~\ref{lem:invert} this identifies $p,\alpha$ and $Q$.
Use Lemma~\ref{lem:scalar} at every remaining pair. The resulting
distance matrix determines the reduced weighted tree by the additive
tree metric theorem \cite{buneman}. To allow zero pendants, add a
fixed $2\epsilon>0$ to every off-diagonal distance. This adds
$\epsilon$ to each pendant, so uniqueness for strictly positive
lengths applies and we can subtract $\epsilon$ afterwards.
\end{proof}
\section{Three observable states}\label{sec:ternary}

We prove Theorem~\ref{ext:alphabet}. For $k\ge4$ the proof of the
main theorem gives the statement, including the reduction to one
entry per extra pair. With three states, we are left with the case
in Proposition~\ref{prop:core} where neither eigenspace has room for
a second orthogonal vector. We will read a single increment of $f$
at two different starting points.

\subsection{An increment at half the short distance}
Recall $f=\Phi(0)-\Phi$ from \eqref{eq:change}. If the observations give
$L(2h),L(x),L(x+h)$ with the corresponding addition rule in the
second model, they imply
\begin{equation}\label{eq:half}
 D_h f(x)=\tfrac12 f(2h).
\end{equation}

\begin{lemma}\label{lem:half}
If the rate parameters differ and $h>0$, equation
\eqref{eq:half} has at most one solution $x\ge h$.
\end{lemma}
\begin{proof}
The right side is the average of $D_h f(0)$ and $D_h f(h)$.
If $x=h$ is a solution, both equal the average. Every later
value is larger by property $(V)$ in Lemma~\ref{lem:secant}.
If $x>h$ is a solution, at least one of the values at $0,h$ is
no larger than $D_h f(x)$, and again every later value is larger.
\end{proof}

\subsection{The surviving mixed moments}
Let $w,z$ be orthonormal modes with decays $\mu,\lambda$, respectively,
and $\inner{w^2}{w}=0$. Expanding in $1,w,z$ gives
\begin{equation}\label{eq:products}
 w^2=1+\sigma z,\qquad wz=\sigma w+\rho z,\qquad
 z^2=1+\rho w+\kappa z .
\end{equation}
We may choose $\sigma>0$, since $w^2\ne1$. If $\kappa=0$,
then $\rho\ne0$ since $z^2\ne1$, and we order the modes with
$\mu<\lambda$ before choosing signs.

Use the common labeling of Lemma~\ref{lem:tied}. Put
\[
 h=\mu r,\quad H=\lambda r,\quad Z_1=\mu l,\quad W_1=\lambda l,
 \qquad P=\mu A+\lambda(e+r).
\]
Thus $2h,2H$ are the arguments at the short cherry and
$Z_1,W_1$ those at a longest pair. All four give pair readings.
To indicate which other arguments are observable, a word such as
$wzw$ below lists the functions applied to the leaves in the given
order. The moment is the listed coefficient times $L$ of the argument.
\begin{center}
\begin{tabular}{cccc}
leaves & functions & coefficient & argument \\
\hline
$234$ & $wzw$ & $\sigma$ & $Z_1+H$ \\
$234$ & $zzz$ & $\kappa$ & $W_1+H$ \\
$234$ & $zwz$ & $\rho$ & $W_1+h$ \\
$124$ & $wwz$ & $\sigma$ & $P$ \\
$1234$ & $wwwz$ & $\sigma\rho$ & $P+h$
\end{tabular}
\end{center}
For example, the arms of $234$ are $l-r,r,r$. In the last row
the products $w^2$ and $wz$ have just the $z$ component in common,
so the middle edge contributes $\lambda e$ by \eqref{eq:four}.
All coefficients are common to both models. We use a row only if
its coefficient is nonzero.

\begin{lemma}\label{lem:ternary}
These mixed moments, together with the remaining triple and quartet
moments, determine the rate law in the outstanding three-state case.
\end{lemma}
\begin{proof}
Suppose the rate parameters differ, ordered as in \eqref{eq:change}.
The first row gives \eqref{eq:half} with step $H$ at $Z_1$.
If $\kappa\ne0$, the second row gives the same equation at $W_1$.
As $W_1>H$ and $Z_1\ne W_1$, Lemma~\ref{lem:half} forces $Z_1<H$.
In particular $\mu<\lambda$. This last ordering holds by choice
when $\kappa=0$.

First suppose $\rho\ne0$. The last three rows give
\eqref{eq:half} with step $h$ at $W_1$ and $P$. Both exceed $h$,
so $P=W_1$, or $\mu A=\lambda b$. Hence
\[
 Z_1=\mu l\ge\mu A=\lambda b\ge\lambda r=H .
\]
This rules out $\kappa\ne0$. For $\kappa=0$ interchange $w$ and $z$
in the last two rows. They have nonzero coefficients $\rho$ and
$\rho\sigma$, giving the step $H$ at $\lambda A+\mu(e+r)>H$.
The first row supplies it at $Z_1\ge H$. Equality of the starting
points forces $\lambda A=\mu b$, incompatible with
$\mu A=\lambda b$ since $A,b>0$ and $\mu<\lambda$.

Finally suppose $\rho=0$. Then $\kappa\ne0$ and $Z_1<H$.
Put $B=\mu(a+e+r)+\lambda b$. On $123$ the word $wzw$ gives
$\sigma L(B)$. On $1234$ the word $wzwz$ gives
$\sigma^2 L(B+H)$, since $wz=\sigma w$. Thus the step $H$ occurs
at $B$ and at $W_1$. Yet
\[
 H\le\lambda b<B\le Z_1+\lambda l/2<W_1,
\]
where $Z_1<H<W_1/2$ by $2r=s<l$. This contradicts
Lemma~\ref{lem:half} once more.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ext:alphabet}]
Proposition~\ref{prop:core} and Lemma~\ref{lem:ternary} identify
the transform on a quartet. Apply Lemmas~\ref{lem:invert}
and~\ref{lem:scalar} and the same tree metric argument as in the
main theorem.
\end{proof}

\section{Why the thresholds are sharp}\label{sec:sharp}
The examples use an equal-input generator with its positive decay
absorbed into the scaled lengths. With any fixed positive composition,
an argument length $x$ represents physical length $\alpha x/\lambda$.

\begin{proof}[Proof of Theorem~\ref{ext:threshold}]
On an equilateral tripod with pendant argument $x$, the partition
weights are determined by $L(2x)$ and $L(3x)$. The first gives
each pair connectivity and the second is the probability that all
three leaves stay connected. Thus the probability of joining only
a specified pair is $L(2x)-L(3x)$, and the all-singleton probability
is $1-3L(2x)+2L(3x)$. For the choices
\[
 (p,\alpha,x)=\left(\frac{31}{76},1,\frac{19}{7}\right)
 \quad\text{and}\quad
 \left(\frac{7}{16},2,1\right)
\]
the two readings are identical, namely $1/2$ and $121/256$.
Coloring the blocks with the same $\pi$ gives identical full laws.
Use the respective pendant lengths on equidistant stars of any size.
Every triple then has the corresponding tripod law, so all triple
marginals agree.

For two states take uniform frequencies, with contrast $u=\pm1$.
Use a resolved quartet with all pendants $s/2$ and middle length $s$.
Odd products of the contrasts have mean zero by state symmetry.
The within-pair and crossing products have means $L(s)$ and $L(2s)$,
respectively. The fourth product has mean $L(2s)$ by $u^2=1$.
For the choices
\[
 (p,\alpha,s)=\left(\frac3{11},1,\frac{11}{5}\right)
 \quad\text{and}\quad
 \left(\frac13,2,1\right)
\]
these readings are $1/2$ and $11/27$ in both models.
Products of $1,u$ form a basis on the binary pattern space, so
the full distributions agree.
\end{proof}

Positive mutual distances have a precise role. If two leaves have
zero distance, their states agree almost surely. Conversely, for a
positive distance the transition matrix conditional on any positive
rate has positive entries by irreducibility, so disagreement has
positive probability. The data thus reveal coincident leaves. After
choosing one label at each distinct position, four positions suffice
for $k\ge3$. With three positions the tripod collision survives
duplicating any leaf by a zero-length cherry.

\section{Different compositions at invariant sites}\label{sec:composition}
The shared-composition assumption gave the stationary frequencies
directly from a marginal. In the equal-input case we can recover
them even when the invariant sites use a different distribution.

\begin{proof}[Proof of Theorem~\ref{prop:separate}]
Write $\eta$ for the invariant composition. At two distinct states
$x,y$, a pair table of positive distance has entry
\[
 J_{xy}=\pi_x\pi_y(1-L(d)),
\]
where $d$ includes the positive decay. Only the variable class
contributes. For any distinct $x,y$, take a third state $z$.
The ratio $J_{xz}/J_{yz}$ gives $\pi_x/\pi_y$, hence all of $\pi$
by normalization. The marginal at a leaf then gives
$p(\eta-\pi)$. Subtract the coordinate $p(\eta_x-\pi_x)$ from
the probability of the constant pattern $x,x,x,x$ for each $x$.
This produces exactly the shared-composition law. Apply
Proposition~\ref{prop:equal} and recover $\eta$ when $p>0$.
One fixed off-diagonal entry per additional pair suffices for
the remaining distances by the displayed formula.
\end{proof}
\section{Discussion}

\subsection{Mathematical implications and limitations}
Pairwise recovery can fail when a generator has only one positive
decay. A pair table measures a single path. With four
leaves we can ask whether two paths both transmit without a reset.
A shared edge is counted only once in this event. The resulting
union lengths in \eqref{eq:forest} produce the distinct constraints
in Lemma~\ref{lem:overlap}.

Identifiability is a statement about population probabilities.
Near an invariant fraction of one, the total probability available
for observing any change is small. Near a star the difference
$L(S)-L(S+e)$ in the equal-input proof becomes small even at fixed
$p$. The theorem supplies no uniform accuracy guarantee from a
finite alignment. Reversibility precludes recovery of the root.

\subsection{Open questions and promising directions}
How much four-way information is necessary? Chai and Housworth
\cite[Appendix]{CH} asked about the equations obtained from
equal-input triples. The star examples show that even all triples can miss a rate parameter.
A useful goal is to characterize exactly when a fourth moment is
indispensable across the reversible family.
The half-increment argument compares triple and quartet readings
at a common step. It suggests looking for equal steps furnished by
overlapping triples alone.

Another question is global identification when a continuous
gamma law is replaced by the means of equally probable rate
categories. The spectral formulas still use a Laplace transform,
but its inverse need not have the curvature used here. A first
test would be to decide the addition rules of
Lemma~\ref{lem:overlap} for the resulting finite sum of exponentials
at a fixed number of categories. This is the discretization issue
distinguished in \cite[\S7]{aar}.

\subsection{AI usage}
The-Anh Vu-Le directed the research. AI tools were used to develop
the arguments, write the paper and code, and formalize the proofs.
Separate AI reviews examined the source questions, priority, proofs,
formal statements and exposition. No human verification of the
mathematics is claimed.

\subsection{Lean formalization}
The Lean library~\cite{lean} proves injectivity of the equal-input
pattern law from the partition formula, including three-state
inversion, the quartet assertion of Theorem~\ref{prop:separate}
and recovery of a scaled distance matrix from off-diagonal entries.
For general reversible
models it proves the common-basis argument from a pair operator,
the integrated quartet formula from spectral pruning, the
pairwise criterion and inversion, the analytic comparisons, the
two-distance geometry and the algebraic separation in
Lemmas~\ref{lem:multiple} and~\ref{lem:simple}. The ternary proof
starts with the mixed readings in Section~\ref{sec:ternary}.
The collision proofs use the expanded cell probabilities.

For the general model the passage from a Markov generator to an
orthonormal eigenbasis, the choice of bases within repeated spaces,
and the extraction of the projected moment equations from the data
are arguments on paper. The common labeling for zero pendants, the assembly of the
spectral cases, the equal-input scale conversion, the tree reduction,
additive metric uniqueness and the derivation of the examples' cell
formulas are on paper as well.

\end{document}